\documentclass[11pt,letterpaper]{article}
\usepackage[margin=1.04in,headheight=14pt,footskip=31pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,array,tikz}
\usepackage[hidelinks,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={Finite-Size Powers Batching for Reed-Solomon Codes and Adaptive Soundness in WHIR},pdfauthor={Qian Peng and Peiwei Wu}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}
\theoremstyle{remark}
\newtheorem*{analytic}{Analytical remark}
\newcommand{\F}{\mathbb F}
\newcommand{\V}{\mathcal V}
\newcommand{\RS}{\mathop{\rm RS}}
\newcommand{\I}{\mathcal I}
\newcommand{\Joint}{\mathsf{Joint}}
\newcommand{\Live}{\mathsf{Live}}
\newcommand{\T}{\mathcal T}
\newcommand{\Prb}{\mathop{\rm Pr}}
\newcommand{\id}[1]{\texttt{\small #1}}
\newcommand{\eprint}[1]{\href{https://eprint.iacr.org/#1}{ePrint #1}}
\newcommand{\software}[2]{\href{https://github.com/#1}{\texttt{#2}}}

\title{Finite-Size Powers Batching for Reed--Solomon Codes\\
and Adaptive Soundness in WHIR}
\author{Qian Peng\thanks{Corresponding author: \href{mailto:qianpeng@student.unimelb.edu.au}{\texttt{qianpeng@student.unimelb.edu.au}}.} \and Peiwei Wu}
\date{December 28, 2026}

\begin{document}
\maketitle
\begin{abstract}
For $r+1$ fixed words on $N$ distinct field points, batched with powers of one uniform seed, we bound the number of exceptions to same-set Reed--Solomon agreement at dimension $k$ and threshold $A$ by $2r(N-A+1)$ when $2A\le N+k$ and by $r(N-A+1)$ above that boundary, under explicit integer tests.
Under our moment test a violation would force the witnesses onto two curves, each supporting at most half the proposed bound. Of 36 subgroup examples at length $65\,536$, 34 attain the bound by a power map. In the other two, the formal certificates give upper bounds only, and we prove attainment separately by a split cubic.
For four words with no common fit on $33\,792$ positions at dimension $2048$, we bound adaptive acceptance in a six-round public-coin WHIR game by $2(33/64)^{200}+238293/q$. This is at most $2^{-128}$ in six specified fields of order $q$.
The Lean~4 development verifies the counting bounds, the 34 power-map instances, the same-set equivalence and the six-round guarantee.
\end{abstract}

\section{Introduction}

A verifier that reads several Reed--Solomon oracles can replace them by a single word using the coefficients $1,z,\ldots,z^r$. A natural way to budget the error is to ask how often the resulting word can look close to the code. In a fold, however, the verifier needs to recover both input values above \emph{each} position on which a candidate agrees. Knowing that the inputs agree with codewords somewhere else does little to justify that step. This is why the agreement set is part of the soundness argument in WHIR~\cite{whir}.

Consider a concrete decision. Four words have length $65\,536$ and the code has dimension $2048$. Suppose that the required number of agreements is $33\,792$. The exceptional-seed count we obtain is $190\,470$. Requiring one more agreement cuts the bound to $95\,232$. Both values are attained, for example, on the subgroup in the degree-five extension of BabyBear. The relative change in agreement is small enough to disappear in a rate calculation. Its effect on the exceptional-set size comes from the number of distinct polynomial descriptions that can coexist on the domain.

\paragraph{Results.}
The key step in the moment argument forces any putative violation onto two curves whose combined capacity is too small. The proof selects a common sample size and a minimum number of seeds per curve. Both parameters can be chosen by integer arithmetic, even at the last threshold in the two-curve regime. Interpolation on a pinned set of coordinates supplies a second bound when the tests fail. We then give matching constructions and carry the count through a particular adaptive interaction. Table~\ref{tab:road} separates the quantifiers on these results. In particular, extremality for a batching event says nothing by itself about the probability of acceptance at the last verifier move.

\begin{table}[ht]
\centering\small
\caption{Scope of the results. Here $M=r(N-A+1)$ and $q$ is the challenge-field size.}
\label{tab:road}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{.25\linewidth}>{\raggedright\arraybackslash}p{.334\linewidth}>{\raggedright\arraybackslash}p{.345\linewidth}@{}}
\toprule
Question & Hypotheses & Conclusion\\
\midrule
How many seeds? & Injective evaluation, tests of Theorem~\ref{thm:cap} & At most $2M$ or $M$\\
If the tests fail? & Any $k<A\le N$ & At most $M\binom Nk/\binom Ak$\\
Can the bounds be met? & Six rows and six fields, subgroup evaluation & Exact at all starts, 34 by the formal construction\\
What does a verifier gain? & Fixed, jointly far input and the schedule of Section~\ref{sec:game} & A bound against every adaptive strategy\\
\bottomrule
\end{tabular}
\end{table}

\paragraph{Prior bounds.}
Ben-Sasson, Carmon, Ishai, Kopparty and Saraf~\cite[Theorems 1.5 and 6.1]{bciks} prove correlated agreement for low-degree parameterized curves. In the unique-decoding range, more than $rN$ close parameters force a common fit. Arnon, Chiesa, Fenzi and Yogev~\cite[Definition 4.9, Corollary 4.11 and Theorem 5.2]{whir} formulate the mutual condition used by WHIR and give the $rN/q$ estimate in the interior of that range. The $rN$ count also follows at $2A=N+k$ directly from the common-fit theorem. Indeed, if more than $rN$ seeds are close, a common fit on $A$ coordinates determines every close mixture by uniqueness, since the distance is $2(N-A)+1$. An exceptional witness then needs an extra agreement outside the full common fit, giving at most $r(N-A)$ seeds by root counting. Thus the natural baseline for our four-word example is $196\,608$. Our two curves interpolate polynomials at \emph{different} seeds.

Hab\"ock~\cite[Theorem 2]{hab} treats two words by adapting the Guruswami--Sudan analysis to the mutual condition. Bordage, Chiesa, Guan and Manzur~\cite[Theorems 6.1 and 9.2, Lemma 9.3]{bcgm} cover MDS generators for linear codes and polynomial generators for Reed--Solomon codes. For powers over the full field their Reed--Solomon estimate gives an exceptional count of
$rN^2(m+1/2)^7/(3\rho^{3/2})$ when $m\ge3$, $\rho=k/N$ and $A/N\ge(1+1/(2m))\sqrt{\rho}$. A more pertinent comparison at fixed positive slack from the Johnson radius is the linear-in-$N$ estimate for powers of Ben-Sasson, Carmon, Hab\"ock, Kopparty and Saraf~\cite[Theorem 4.6]{bchks}. Dao, Kominers and Thaler~\cite[Theorem 4.4]{dkt} give an explicit two-word estimate in every characteristic. These results cover thresholds for which our two-curve test can fail. Our objective is to determine the finite multiplier where the test succeeds.

The closest counting argument is Manzur's~\cite[Lemmas 4.5--4.10 and Theorem 7.1]{manzur}. Write $\Delta=N-k+1$, $\delta=(N-A)/N$ and $J=1-((k-1)/N)^{1/(r+2)}$. For $2N\delta<\Delta$ and $\delta<J$, his bound on the count is
$15r\max\{1,N\delta,\delta/(J-\delta)\}$. At the four-word threshold above, $J>1/2$ and $N\delta=31744$, giving $1\,428\,480$ by this estimate. We use his root-incidence estimate and interpolation principle, selecting a single exceptional witness even when decoding lists are larger than one. We force a second curve on the residual seeds, then use a three-set union inequality to exclude every further witness. This step both fixes the multiplier and permits some thresholds outside unique decoding.

Yuan and Zhu~\cite[Theorem 1.1 and Proposition A.3]{yz} obtain the factor $rL(N-A+1)$ and matching examples for explicitly chosen prime-field evaluation sets, with $L$ determined by a rate and slack parameter, under asymptotic length, field-size and nonintegrality hypotheses. Their consecutive powers of a primitive element need not form the prescribed subgroup. In the small-radius direct range $(r+2)E\le N-k$, Chojecki's public notes~\cite{choj} already prove the exact finite-parameter count $\max|\I|=\min\{q,r(N-A+1)\}$ together with fresh-root attainment, overlapping Case~1 of Theorem~\ref{thm:cap} and the direct-range part of Theorem~\ref{thm:attain}. Our headline four-word threshold has $5E=158\,720>63\,488=N-k$ and lies strictly outside that range; our upper tests allow any injective domain, require no asymptotic length threshold, and determine the multiplier transition on prescribed subgroups. We adapt Yuan and Zhu's split-fibre idea in an explicit cubic calculation in Section~\ref{sec:sharp}.

\paragraph{From a count to a game.}
Our starting point for the protocol is the public-game formalization of Peng and Wu~\cite{prior}. Its multi-constraint batching combines several claims on a single oracle. Here the first challenge combines different received words. The new step is to connect failure of joint proximity to the live state of the constrained suffix on exactly the selected agreement set. We compare the proof with other Lean developments and with the parameter calculations in Ethereum's \texttt{soundcalc}~\cite{sc} in Section~\ref{sec:formal}. Throughout, theorem numbers for papers with extended versions refer to the linked full texts.

\section{Same-set mutual correlated agreement}\label{sec:same}

Let $\F$ be a finite field of order $q$, let $x_1,\ldots,x_N$ be distinct elements of $\F$, and suppose
\[
 1\le k<A\le N,\qquad r\ge1,\qquad E=N-A,\qquad \delta=E/N .
\]
Write $\V_k=\F[X]_{<k}$ and $\RS(x,k)=\{(P(x_i))_{i=1}^N:P\in\V_k\}$.
The $r+1$ received words $w_0,\ldots,w_r\in\F^N$ are arbitrary and are fixed before the seed is drawn. We write
\[
 W_i(Z)=\sum_{j=0}^r w_j(i)Z^j,\qquad f_z(i)=W_i(z).
\]
A witness at $z$ consists of $S\subseteq [N]$ with $|S|\ge A$ and $P\in\V_k$ with $P(x_i)=f_z(i)$ for every $i\in S$. It is \emph{exceptional} if there is no tuple $Q_0,\ldots,Q_r\in\V_k$ for which
\begin{equation}\label{eq:compat}
 Q_j(x_i)=w_j(i)\quad(i\in S,\ 0\le j\le r),
 \qquad P(X)=\sum_{j=0}^r z^j Q_j(X).
\end{equation}
Let $\I$ consist of the seeds with at least one exceptional witness. Even if some other witness at the same seed satisfies~\eqref{eq:compat}, that seed belongs to $\I$. The full-field probability is $|\I|/q$, with zero included in the sample space.

\begin{lemma}[Same-set equivalence]\label{lem:same}
A seed is exceptional precisely when the mixture fits on a set of at least $A$ positions on which some input word has no fit. For $k=2^m$, this gives the set equality
\[
 \I=\id{badSeeds}\bigl(\id{rsSpace}(x,m),w,\delta\bigr)
\]
with the definitions of the WHIR game.
\end{lemma}
\begin{proof}
Fix the witness set $S$. If each input fits on $S$, choose its fitting polynomial. The difference between their mixture and $P$ has degree below $k$ and vanishes at $|S|\ge k$ distinct points. Thus the second condition in~\eqref{eq:compat} follows from the first. Conversely, a failed fit for even one input precludes such a tuple.

In the game, largeness is the rational inequality $(1-\delta)N\le |S|$. A fit is a restriction of an element of the evaluation subspace. Passing between a polynomial of degree below $2^m$ and its vector of $2^m$ coefficients, including the zero vector, preserves evaluation. This identifies the sets before taking cardinalities. Traversing a bijective enumeration of the field counts each seed exactly once.
\end{proof}

For arbitrary $k$, we use the same event to define the mutual correlated agreement (MCA) error, taking the maximum of $|\I|/q$ over all fixed inputs. The order of these choices will also be used conditionally in a transcript. At a given node all words involved in the next challenge must already be fixed.

\section{Finite-size bounds for powers batching}\label{sec:upper}

Set $j=r+1$, $h=j+1$ and
\begin{equation}\label{eq:cap}
 M=r(E+1),\qquad
 B=B(A)=
 \begin{cases}
 2M & \text{if }2A\le N+k,\\
 M & \text{if }2A>N+k .
 \end{cases}
\end{equation}
One way to prove a bound on $|\I|$ would be to list all possible agreement domains. Instead, we ask how many exceptional witnesses can share a polynomial description in the seed variable. A description supporting many seeds must explain almost $A$ coordinates of \emph{every} input word. Two such descriptions leave very little room for a third witness.

\begin{theorem}[Finite powers bound]\label{thm:cap}
For every fixed input on an injective domain, $|\I|\le B$ under either of the following conditions.
\begin{enumerate}
\item The direct inequality $hE\le N-k$ holds. In this case $|\I|\le M$.
\item Either $2A\le N+k$ or both $N,k$ are even with $E\ge3$. In addition, there are integers $L,t$ satisfying
\begin{gather}
 h\le L\le t\le\lfloor B/2\rfloor+1,\qquad At>jN,\qquad
 d_L=\left\lfloor\frac{rE}{L-r}\right\rfloor,\label{eq:range}\\
 3A>N+3(k-1)+2d_L,\label{eq:pack}\\
 N\left(\frac{A}{N}-\frac{j}{t}\right)^h
   > k-1+\frac{(L-h)N}{t-j} .\label{eq:rich}
\end{gather}
\end{enumerate}
\end{theorem}

\subsection{Incidences on one curve}

Choose one exceptional witness $(S_z,P_z)$ per $z\in\I$ and keep it throughout. A curve $Q$ is a polynomial $Q(X,Z)=\sum_{b=0}^r Q_b(X)Z^b$ with coefficients in $\V_k$. Define
\[
 C_Q=\{i:W_i(Z)=Q(x_i,Z)\},\qquad
 \I_Q=\{z\in\I:P_z(X)=Q(X,z)\}.
\]
The first equality is formal in $Z$ and the second is formal in $X$. For example, a seed at which $W_i(z)=Q(x_i,z)$ need not put $i$ in $C_Q$. Precisely these extra agreements pay for exceptional seeds in the next count.

\begin{lemma}[Incidences and interpolation]\label{lem:curve}
Writing $c=|C_Q|$, one has
\begin{equation}\label{eq:curve}
 |\I_Q|\max\{1,A-c\}\le r(N-c),\qquad |\I_Q|\le M .
\end{equation}
If $|\I_Q|\ge L>r$, then $c\ge A-d_L$. Distinct curves satisfy
$|C_Q\cap C_R|\le k-1$, and $z\in\I\setminus\I_Q$ implies $|C_Q\cap S_z|\le k-1$.
Any $j$ distinct seeds in $\I$ determine a curve through their selected polynomials, and their common witness positions belong to its coefficient set.
\end{lemma}
\begin{proof}
Count $(z,i)$ with $z\in\I_Q$ and $i\in S_z\setminus C_Q$. For every such seed this difference is nonempty by exceptionality, and has size at least $A-c$. Each coordinate outside $C_Q$ contributes at most $r$ roots of its nonzero discrepancy polynomial. This proves the first inequality of~\eqref{eq:curve}. If $c\ge A-1$, then $N-c\le E+1$. Otherwise divide by $A-c$ and use $(N-c)/(A-c)=1+E/(A-c)$. For $c<A$ rearrange the first inequality to obtain $(L-r)(A-c)\le rE$ when $|\I_Q|\ge L$. The conclusion for $c\ge A$ is automatic.

On $C_Q\cap C_R$ every pair of corresponding spatial coefficients agrees. On $C_Q\cap S_z$ the two polynomials $Q(X,z)$ and $P_z(X)$ agree. In either case $k$ positions would force equality by interpolation. Finally, interpolate the $k$ coefficients of the selected $P_z$ separately at the $j$ seeds. At a common witness position $i$, the resulting $Q(x_i,Z)$ and $W_i(Z)$ agree at $r+1$ seeds and hence coincide.
\end{proof}

When $hE\le N-k$, interpolate through any $j$ seeds. The intersection of their agreement sets with any further witness set has at least $N-hE\ge k$ positions, forcing that witness onto the curve. If fewer than $j$ seeds exist, $|\I|\le r\le M$ already. This proves the first case (which recovers the direct-range bound recorded in~\cite{choj}).

The unit in $E+1$ can be essential even in this case. For the constant code at $N=4$, take $A=3$, $r=1$ and $W_i(Z)$ equal to $0,0,Z,Z-1$, respectively. Seeds $0$ and $1$ each extend the two fixed agreements by one. This illustrates the integer correction to the small-radius bound printed in Lemma~6.2 of~\cite{bcgm}, also recorded in ArkLib's MDS-generator development~\cite{ark}. Here $E=1$ and $3E=\Delta-1$.

\subsection{Forcing a rich curve}

\begin{lemma}[Shifted moment]\label{lem:moment}
Assume~\eqref{eq:range} and~\eqref{eq:rich}. Every $t$-element $J\subseteq\I$ contains at least $L$ selected seeds on one curve.
\end{lemma}
\begin{proof}
Suppose that every curve contains at most $L-1$ selected seeds from $J$. For a $j$-subset $D\subset J$, put $U_D=\bigcap_{z\in D} S_z$ and interpolate through $D$. There are at most $L-1-j=L-h$ further seeds of $J$ on this curve. Each other seed meets $U_D$ in at most $k-1$ witness positions, by Lemma~\ref{lem:curve}. Thus
\begin{equation}\label{eq:last}
 \sum_{z\in J\setminus D}|U_D\cap S_z|\le H,
 \qquad H=(k-1)(t-j)+(L-h)N .
\end{equation}
Let $u_i$ count the sets $S_z$ with $z\in J$ that contain $i$, and set $v_i=\max\{0,u_i-j\}$. At each of the $h$ steps of an ordered choice of distinct incident seeds, there are at least $v_i$ choices whenever $v_i>0$. Counting first by position and then by the ordered prefix of length $j$ gives
\[
 \sum_{i=1}^N v_i^h\le Ht^j .
\]
The shift by $j$ makes this estimate valid even if all previously selected seeds hit the current position. Since $\sum_i v_i\ge At-jN>0$, the power-mean inequality gives
\[
 N(At-jN)^h\le N^h\sum_i v_i^h\le N^hHt^j .
\]
Multiplying by $t-j\le t$ contradicts the integer form of~\eqref{eq:rich},
\begin{equation}\label{eq:integer}
 N(At-jN)^h(t-j)>H(Nt)^h .\qedhere
\end{equation}
\end{proof}

\subsection{Why the multiplier changes}\label{sec:multiplier}

\begin{proof}[Proof of Theorem~\ref{thm:cap}, second case]
Suppose $|\I|>B$. We claim that every curve contains at most $\lfloor B/2\rfloor$ of the selected seeds. When $B=2M$, this is~\eqref{eq:curve}. When $B=M$, that same inequality ensures a seed off each curve. For such a seed,
\[
 c+A\le N+|C_Q\cap S_z|\le N+k-1,\qquad
 A-c\ge 2A-N-k+1 .
\]
Strict inequality $2A>N+k$ and even $N,k$ make the last quantity at least three. Hence, for $E\ge3$,
\[
 |\I_Q|\le r(1+E/3)\le r(E+1)/2.
\]
This is the only step using the parity and error assumptions.

Apply Lemma~\ref{lem:moment} to $t$ seeds of $\I$, obtaining a curve $Q$. At least $\lfloor B/2\rfloor+1$ seeds remain outside $\I_Q$, so a second application there gives a distinct curve $R$. Both coefficient sets have size at least $A-d_L$. If a selected witness lay off both, each of the three pairwise intersections among $C_Q,C_R,S_z$ would have size at most $k-1$. Their union would therefore contain at least $3A-2d_L-3(k-1)>N$ positions. Thus $\I=\I_Q\cup\I_R$, contradicting the half bound on each curve.
\end{proof}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=0.85cm,y=0.64cm,font=\small]
\foreach \p/\lab/\val/\rgt/\lft in {0/{2A=N+k}/{k-2}/3.50/2.70,7.5/{2A=N+k+2}/{k}/3.85/2.35}{
\begin{scope}[xshift=\p cm]
\draw[black!50,thin] (0,0) rectangle (6.2,1.36);
\fill[black!9] (\lft,0) rectangle (\rgt,1.36);
\filldraw[fill=black!28] (0,.79) rectangle (\rgt,1.36);
\filldraw[fill=black!28] (\lft,0) rectangle (6.2,.57);
\node at (1.2,1.075) {$U$};
\node at (5,.285) {$V$};
\node at (3.1,1.93) {$\lab$};
\draw[thin] (\lft,-.08)--(\lft,-.35)--(\rgt,-.35)--(\rgt,-.08);
\node[below] at (3.1,-.36) {$\val$};
\end{scope}}
\end{tikzpicture}
\caption{Minimum overlap of two sets of $A-1$ coordinates, drawn schematically for even $N,k$ and $k\ge2$. At equality the overlap leaves room for a vanishing factor of degree $k-2$ and one further power of $X$. One step to the right it forces identical curves.}
\label{fig:step}
\end{figure}

\subsection{Choosing the certificate and checking an interval}\label{sec:bands}

For a fixed $A$, take $t=\lfloor B/2\rfloor+1$. Increasing $t$ in the positive-density range improves the left side of~\eqref{eq:rich} and cannot increase the right side. Write $R=3A-N-3(k-1)$. If $R\le0$, packing is impossible. Otherwise its least allowable cutoff is
\begin{equation}\label{eq:lmin}
 L_{\min}=r+\max\left\{2,\left\lfloor\frac{rE}{\lceil R/2\rceil}\right\rfloor+1\right\}.
\end{equation}
Indeed, $2\lfloor rE/(L-r)\rfloor<R$ is equivalent to $rE<\lceil R/2\rceil(L-r)$. Smaller feasible $L$ makes~\eqref{eq:rich} easier. The reference calculators try $64$ first when admissible, then~\eqref{eq:lmin}. For $(N,k,A,r)=(64,2,48,3)$ the sample has size $26$, so $64$ is unavailable. The minimum $L=5$ works and gives $51$.

The direct test covers the suffix beginning at
\[
 A_{\rm dir}=N-\left\lfloor (N-k)/(r+2)\right\rfloor .
\]
On an integer interval $[a,b]\subseteq[k+1,N]$, it suffices to check this test at $a$. Alternatively, check the branch and parity condition at $b$, take $t\le\lfloor B(b)/2\rfloor+1$, and check~\eqref{eq:range}--\eqref{eq:rich} at $a$ with the same $L,t$. Indeed $B$ is nonincreasing even across the jump, $d_L$ can only decrease, and the residual $At-jN$ can only increase. Checking the upper endpoint for $E\ge3$ is essential when that condition is used.

A list of triples $(b,L,t)$ certifies successive intervals by advancing the current start to $b+1$. The empty list succeeds when the start has passed $N$. A direct interval ignores its last two entries. For example, the complete list for the first row of Table~\ref{tab:bands} is
\[
 (23530,87,84015),\quad(24108,87,82859),\quad
 (49407,47,16131),\quad(65536,0,0).
\]
To reproduce the lists, start with the direct interval and set $b=A_{\rm dir}-1$. While $b>k$ and $[b,b]$ passes, take maximal $t$ at $b$ and binary search for the least feasible $a$ using~\eqref{eq:lmin}. Record the triple and set $b=a-1$.

\begin{table}[ht]
\centering\small
\caption{Thresholds for $N=65\,536$. The power-map profiles start at $A_s$ with count $B_s$. The archived lists start at $A_0$. The last three columns describe one additional interval $[a,A_0-1]$ certified by~\eqref{eq:adjacent} with the range and packing tests.}\label{tab:bands}
\begin{tabular}{@{}rrrrrrrrr@{}}
\toprule
$k$ & $r$ & $A_s$ & $B_s$ & $(N+k)/2$ & $A_0$ & $a$ & $L$ & $t$\\
\midrule
1024&2&24576&163844&33280&23528&23188&179&84021\\
4096&2&33792&126980&34816&32780&32768&9&65517\\
1024&3&30720&208902&33280&28560&28523&17&110935\\
2048&3&33280&193542&33792&32781&32766&11&98272\\
512&4&30720&278536&33024&29242&29185&19&145185\\
32&8&32768&524304&32784&30895&30478&30&277145\\
\bottomrule
\end{tabular}
\end{table}

These six lists cover $215\,436$ thresholds counted by family, a gain of $8070$ over starting at $A_s$. The complete collection comprises 50 intervals in 13 families. At $N=2^{34}$, $k=4$, $r=62$ the list starts at $12\,236\,440\,007$. The six other tuples $(\log_2 N,k,r,A_0)$ are
\[
\begin{array}{lll}
 (6,2,3,43), & (17,256,5,53976), & (20,1024,7,485627),\\
 (24,4096,13,9636622), & (27,131072,7,62134602), & (32,1048576,6,1518506045).
\end{array}
\]
The bounds apply whenever an injective domain exists.

\begin{analytic}[Where the integer test stops]
The archive proves sufficiency of the lists. For these 13 families the listed starts also minimize the start of a suffix for \emph{this test}. To reproduce the arithmetic, at $A=A_0-1$ first check $hE>N-k$. With $t=\lfloor B(A)/2\rfloor+1$, test~\eqref{eq:range}--\eqref{eq:integer} at~\eqref{eq:lmin}, rejecting if $R\le0$. All 13 singleton tests fail. Any interval containing that singleton would supply parameters for it, so repartitioning alone cannot extend the suffix. This calculation, and the refinements below marked as analytical remarks, are outside the formal certificates.
\end{analytic}

\begin{analytic}[Keeping adjacent moments]
There is room in the passage from~\eqref{eq:last} to~\eqref{eq:integer}. Put $\mu=At/N$. In the second case of Theorem~\ref{thm:cap} one may replace~\eqref{eq:rich} by
\begin{equation}\label{eq:adjacent}
 \mu>L-1,\qquad
 N\left(\prod_{b=0}^{j-1}\frac{\mu-b}{t-b}\right)(\mu-L+1)>(k-1)(t-L+1).
\end{equation}
This uses the factorial moments of~\cite[Section 5]{manzur}. For a direct proof, let $D_b$ be the mean intersection size over all $b$-element subsets of the $t$ seed indices (allowing equal witness sets at distinct seeds), with $D_0=N$. Then
$D_b=\sum_i\binom{u_i}{b}/\binom tb$.
Write $\bar u=\sum_i u_i/N\ge\mu$. The weights $\binom{u_i}{b}$ are nondecreasing in $u_i$, so their weighted sum against $u_i$ is at least $\bar u\sum_i\binom{u_i}{b}\ge\mu\sum_i\binom{u_i}{b}$, by summing the pairwise products of differences. It follows that
\[
 (t-b)D_{b+1}\ge(\mu-b)D_b,\qquad 0\le b\le j.
\]
In the absence of a rich curve, for each $j$-subset $D$ designate $L-h$ of its continuations to include every on-curve continuation. Charge these at most $|U_D|$ each and all others at most $k-1$. Averaging yields
\[
 (t-j)D_{j+1}\le(L-h)D_j+(t-L+1)(k-1).
\]
Combining the two estimates contradicts~\eqref{eq:adjacent}. The contradiction in Section~\ref{sec:multiplier} now applies unchanged. At fixed $L,t$ the new test improves with $A$, so the extra intervals in Table~\ref{tab:bands} follow by direct substitution at their left endpoints. They add $878$ thresholds. For the length-$2^{34}$ family, $(96,153246304550)$ extends the list down to $12\,093\,518\,883$, and $(96,157676859394)$ covers the preceding singleton.
\end{analytic}

\subsection{An all-radius bound}\label{sec:all}

\begin{theorem}[Subset averaging]\label{thm:subset}
Without either certificate condition, every fixed input satisfies
\begin{equation}\label{eq:all}
 |\I|\binom Ak\le M\binom Nk .
\end{equation}
\end{theorem}
\begin{proof}
Fix a $k$-set $T$ of positions and consider the seeds with $T\subseteq S_z$. If there are at most $r$, their count is already at most $M$. Otherwise interpolate through $r+1$ of them. Then $T\subseteq C_Q$ by Lemma~\ref{lem:curve}, so every seed in the restriction is on $Q$ and there are at most $M$. Count the pairs $(z,T)$ in the opposite order. Each selected witness contains at least $\binom Ak$ such sets.
\end{proof}

\begin{analytic}[Comparison with circuit counting]
A different fallback may be much smaller. Jo's two-word circuit-incidence estimate~\cite[Lemma 4.1 and Theorem 4.2]{jo} extends to powers as
\[
 |\I|\le \min_{k+1\le b\le A}\left\lfloor
 \frac{r\binom Nb}{\binom{A-1}{b-1}}\right\rfloor .
\]
To see the precise rounding, fix $b$ and an input failing on a witness set $S$. At most one deletion from $S$ can restore a fit if $|S|>b$, since two fits would agree on at least $k$ points. Induction from size $b$, counting each surviving $b$-subset $|S|-b$ times, gives at least $\binom{|S|-1}{b-1}$ nonfitting subsets. For each such subset, reduce the restricted mixture modulo the restricted code. Because the failing input has a nonzero class in the quotient, the corresponding $Z$-coefficient of the quotient mixture is nonzero, so at most $r$ seeds can give zero. Hence $|\I|\binom{A-1}{b-1}\le r\binom Nb$. The reference calculators implement~\eqref{eq:all}. Either bound can be clipped at $q$.
\end{analytic}

\section{Sharpness and finite-field profiles}\label{sec:sharp}

The extremal examples reverse the incidence count. Start with $A-1$ positions on which the coefficient words coincide with a curve. If the mixture agrees at one additional position where the coefficient vectors differ, these $A$ positions witness exceptionality. Indeed, the first $A-1\ge k$ positions already determine the only possible coefficient polynomials. We call the additional agreement a gain.

\subsection{One and two blocks}

\begin{theorem}[Subgroup attainment]\label{thm:attain}
Let $N,k$ be even, $r\le62$, $rN\mid q-1$ and $2rN<q-1$. On the $N$-th roots of unity, $\max_w|\I|=B(A)$ under the direct condition of Theorem~\ref{thm:cap} or its second condition with $L=64$.
\end{theorem}
\begin{proof}
Put $m_0=(q-1)/r$ and let $G$ be the group of $m_0$-th roots of unity. Every element of $G$ has exactly $r$ preimages under $z\mapsto z^r$ by cyclicity. The evaluation subgroup $D$ is contained in $G$. For the single bound (matching the fresh-root mechanism of~\cite{choj} on this subgroup), take $W_i=0$ on a block of size $A-1$ and $W_i(Z)=Z^r-x_i$ elsewhere. Each of the $E+1$ remaining positions gives $r$ distinct gains for the zero curve, with no overlap between positions.

For $2A\le N+k$, take blocks $U,V$ of size $A-1$ with intersection $J$ of size $\max(0,2A-2-N)$. Then $|J|\le k-2$ as in Figure~\ref{fig:step}. The two curves are zero and
\[
 Q(X,Z)=H(X)(Z^r-X),\qquad H(X)=\prod_{i\in J}(X-x_i).
\]
Both have spatial degree below $k$, and they coincide coefficientwise on $J$. Choose $u,v\in G$ so that $D,uD,vD$ are distinct cosets. This is possible since $|G|>2N$. Put $\lambda=(v-1)/(v-u)$, so $\lambda\notin\{0,1\}$, and define
\begin{equation}\label{eq:word}
 W_i(Z)=
 \begin{cases}
 0&i\in U,\\
 Q(x_i,Z)&i\in V\setminus U,\\
 \lambda H(x_i)(Z^r-ux_i)&i\notin U\cup V .
 \end{cases}
\end{equation}
The coefficient agreements on $U$ and $V$ provide the two initial blocks. On the complement of both, subtraction of $Q(x_i,Z)$ gives
$(\lambda-1)H(x_i)(Z^r-vx_i)$, since $\lambda(v-u)=v-1$.

For the zero curve, gain targets $z^r$ are $x_i$ on $V\setminus U$ and $ux_i$ off both blocks. For the second curve they are $x_i$ on $U\setminus V$ and $vx_i$ off both. Within $D$ the indices are disjoint, and the other targets lie in the two separate cosets. Each discrepancy has nonzero leading coefficient. This gives $2(E+1)$ distinct targets and $2M$ exceptional seeds, as required.
\end{proof}

The six rows of Table~\ref{tab:bands} at $A_s$ and the six KoalaBear and BabyBear extension fields in Table~\ref{tab:fields} give 36 instances. All pass the upper tests with $L=64$, and 34 also pass the divisibility test. In fact, the formal profile result proves equality for each of these 34 choices at \emph{every} $A_s\le A\le N$, using the direct branch near $N$. For example, $163844$ exceptions over KoalaBear of degree eight give $\lfloor\log_2(q/163844)\rfloor=230$ bits for one event. In all six rows both degree-four fields fall short of 128 bits at the start, while the extensions of degrees five and eight meet the single-event target.

\subsection{A split cubic for the two remaining starts}

For $p=2130706433$ one has $p\equiv-1\pmod 3$. Thus $3\nmid p^5-1$ and cubing permutes the field. Equation~\eqref{eq:word} supplies only one seed per target in the two four-word cases. The following calculation resolves the two starts using three distinct roots per discrepancy.

\begin{analytic}[Two additional attainments]
Work over $\F_{p^5}$ with the same subgroup of order $65\,536$. Its points all belong to $\F_p$, since $65\,536\mid p-1$. Fix $\theta\in\F_{p^5}\setminus\F_p$. Following the translated split fibres in Yuan and Zhu~\cite[Proposition A.3]{yz}, take monic cubics $P_0,P_1,P_2$ with respective root triples
\[
 (1,12,14),\qquad (2,9,16),\qquad (4,6,17).
\]
All three have quadratic coefficient $-27$ and linear coefficient $194$. The constants are $-168$, $-288$ and $-408$, respectively. Hence $2P_1-P_0=P_2$ as polynomials. With $U,V,J,H$ as before, put
\[
 Q(X,Z)=H(X)P_0(Z-\theta X).
\]
Keep the first two lines of~\eqref{eq:word} and use $2H(x_i)P_1(Z-\theta x_i)$ off both blocks. There the discrepancy from $Q$ is $H(x_i)P_2(Z-\theta x_i)$. On either exclusive block the discrepancy from the opposite curve is $\pm H(x_i)P_0(Z-\theta x_i)$. All these discrepancies have degree three, and $H$ is nonzero at every position used for a gain; each gain at $i$ is witnessed on $U\cup\{i\}$ for the zero curve and on $V\cup\{i\}$ for $Q(X,z)$.

A coincidence $\theta x_i+b=\theta x_{i'}+b'$ between translated roots would force $i=i'$ because $b,b'\in\F_p$ and $\theta\notin\F_p$. At a fixed position off both blocks the two root triples are disjoint. Thus the two curves supply $6(E+1)$ distinct seeds. For these two even dimensions $(k,A)=(1024,30720)$ and $(2048,33280)$ the spatial degrees $|J|+3$ are respectively $3$ and $1025$, both below $k$. The resulting counts $208902$ and $193542$ meet the upper bounds. In fact, for these even dimensions the construction works throughout the certified range below $2A=N+k$, since $|J|\le k-4$ there. Above equality a single block suffices even without a power map. On each of the $E+1$ outside positions put a monic cubic with three fresh roots, possible since $q\ge3(E+1)$. Only equality remains undecided by these constructions.
\end{analytic}

\subsection{Realizing the domains}

\begin{table}[ht]
\centering\small
\caption{Field arithmetic. Entries in the last two columns correspond in order. The integer $g$ is a Lucas witness for $p$.}\label{tab:fields}
\begin{tabular}{@{}lrclcc@{}}
\toprule
Field & $p$ & $g$ & $p-1$ & $d$ & $\nu_2(p^d-1)$\\
\midrule
KoalaBear &2130706433&3&$2^{24}\cdot127$&4,5,8&26,24,27\\
BabyBear &2013265921&31&$2^{27}\cdot3\cdot5$&4,5,8&29,27,30\\
Goldilocks &18446744069414584321&7&$2^{32}\cdot3\cdot5\cdot17\cdot257\cdot65537$&2,3&33,32\\
Mersenne31 &2147483647&7&$2\cdot3^2\cdot7\cdot11\cdot31\cdot151\cdot331$&4,5,8&33,1,34\\
\bottomrule
\end{tabular}
\end{table}

For each factorization in Table~\ref{tab:fields}, $g^{p-1}\equiv1\pmod p$ and
$\gcd(g^{(p-1)/\ell}-1,p)=1$ for every prime divisor $\ell$ of $p-1$.
These tests force order $p-1$ modulo every prime divisor of $p$, proving primality. A multiplicative subgroup of size $2^s$ exists in the extension exactly when $s\le\nu_2(p^d-1)$. For Mersenne31, $p^2-1=2^{32}(2^{30}-1)$, whereas the degree-five group has two-adicity one. That field supports $65\,536$ distinct evaluation points but no multiplicative domain of that order.

For reproducibility, one choice of defining polynomials over each base field, in the degree order of Table~\ref{tab:fields}, is
\[
\begin{array}{ll}
\text{KoalaBear} & X^4-3,\quad X^5+X^2-1,\quad X^8-3,\\
\text{BabyBear} & X^4-11,\quad X^5-2,\quad X^8-11,\\
\text{Goldilocks} & X^2-7,\quad X^3-2,\\
\text{Mersenne31} & X^4+X-1,\quad X^5+X-3,\quad X^8+X-22 .
\end{array}
\]
Every degree $d$ is a prime power $\ell^a$. For each modulus $f$, the executable checks give $X^{p^d}\equiv X\bmod f$ and $\gcd(f,X^{p^{d/\ell}}-X)=1$. The first identity restricts irreducible factor degrees to divisors of $d$ without repetition, and the second eliminates all proper divisors. The abstract fields in Lean need no choice of basis. For the base-field subgroups used above, $g^{(p-1)/N}$ is a generator. For a subgroup available only in an extension, the order calculation proves existence without specifying a generator in these coordinates. The names follow Plonky3~\cite{p3}, without identifying these moduli with its internal representations.

\section{Composing powers batching with an adaptive WHIR game}\label{sec:game}

\subsection{The promise and the state}

For $N=2^n$ with $n\ge1$, let $D$ be a smooth domain, a nonzero multiplicative coset enumerated by successive powers of a primitive $2^n$-th root. Squaring gives the half-size domain $D^2$ with two preimages $x,-x$ per point. The input oracles are fixed. Define
\[
 \Joint(f)\ \Longleftrightarrow\
 \exists S,\ |S|\ge A,\quad
 \forall b\ \exists Q_b\in\V_k\ \forall i\in S,\quad Q_b(x_i)=f_b(i).
\]
Our no-instance promise is $\neg\Joint(f)$. A tuple with a common fit and an incorrect claim about a different functional is outside this promise.

The first challenge carries a batched word and a target into the constrained code used by the verifier. For $k=2^m$, write $u:\{0,1\}^m\to\F$ for a table, $\widetilde u$ for its multilinear extension, and
\[
 \pi_m(x)=(x,x^2,\ldots,x^{2^{m-1}}),\qquad
 P_u(X)=\widetilde u(\pi_m(X)).
\]
The squarefree monomials map bijectively to $X^i$, $0\le i<2^m$, by the binary expansion of $i$. Thus $u\mapsto P_u$ is a bijection onto $\V_k$. For a weight $w\in\F[Y,X_1,\ldots,X_m]$, set
\[
 \T_w(u)=\sum_{b\in\{0,1\}^m}w(u(b),b),\qquad
 \mathcal L_D(g)=\{u:|\{x\in D:g(x)=P_u(x)\}|\ge(1-\delta)|D|\}.
\]
The predicate $\Live_D(g,w,\tau)$ means that some $u\in\mathcal L_D(g)$ has $\T_w(u)=\tau$. The type of the table determines $m$ at each use. We say $w$ has \emph{weight bound} $d$ when replacing $Y$ and any one coordinate by arbitrary affine polynomials in one indeterminate and all other coordinates by constants yields degree at most $d$. This is the substitution condition used in the formalization. For example $w(Y,\mathbf X)=Y$ has bound one.

After an empty first message the verifier draws $z$ uniformly in $\F$. It starts the suffix on $g=\sum_b z^b f_b$ with a fixed weight $w$ and target $\sigma(z)$ for any fixed function $\sigma:\F\to\F$. Under the no-instance promise,
\begin{equation}\label{eq:live}
 \Live_D(g,w,\sigma(z))\quad\Longrightarrow\quad z\in\I(f).
\end{equation}
Indeed, the live table provides a large agreement set with $P_u$. If all inputs fitted that very set, it would witness $\Joint(f)$. Lemma~\ref{lem:same} now applies. The converse would require the candidate to meet the target, which the MCA event does not test.

\paragraph{Conditional error accounting.}
Associate a state to each public history. The root has state $\Joint(f)$, the suffix starts with the live predicate, and a leaf has the truth value of the verifier's actual acceptance test. A prover message leaves the state unchanged. At each false state, after \emph{any} message, suppose the next uniform coin produces a true state with probability at most $\epsilon_i$. If the root is false, acceptance entails a first such transition. Conditioning on its preceding history and summing over its possible rounds gives
\begin{equation}\label{eq:sum}
 \Prb[\text{accept}]\le |\I(f)|/q+\sum_{i=2}^6\epsilon_i .
\end{equation}
This reasoning fixes the adaptive prover's strategy but allows a different continuation for every reply. It also applies after averaging over independent private randomness. The verifier never queries the proof state.

\subsection{The five suffix coins}

Set $(N,k,A,r)=(65536,2048,33792,3)$ and $\delta=31/64$. In Table~\ref{tab:coins} scalars are uniform over the field and positions are sampled uniformly with replacement. All draws are fresh conditional on the public history.

\paragraph{Fold and sumcheck.}
The prover sends a polynomial $p$ of degree at most $d$ and the verifier checks $p(0)+p(1)=\tau$. It draws $\alpha$, fixes the first Boolean variable of $w$ at $\alpha$, replaces the target by $p(\alpha)$ and folds the word to
\[
 g'(x^2)=g_0(x^2)+\alpha g_1(x^2),\qquad
 g_0(x^2)=\frac{g(x)+g(-x)}2,\qquad
 g_1(x^2)=\frac{g(x)-g(-x)}{2x}.
\]
Failure of an algebraic check precludes acceptance. Otherwise the next state tests liveness with the updated data.

Outside the exceptional set for $(g_0,g_1)$, a folded candidate on $S$ gives fits $R_0,R_1$ on $S$ of degree below $2^{m-1}$. Hence $R_0(X^2)+XR_1(X^2)$ fits the old word on both points above every element of $S$. The resulting old table $u$ restricts at $\alpha$ to the folded candidate, since the folded polynomials agree on at least $2^{m-1}$ points. In detail, the two Boolean slices $u_0,u_1$ encode $R_0$ and $R_0+R_1$, so replacing them by $(1-\alpha)u_0+\alpha u_1$ replaces $R_0(X^2)+XR_1(X^2)$ by $R_0+\alpha R_1$.

For this $u$ the honest message is
\[
 p_u(T)=\sum_{b\in\{0,1\}^{m-1}}
 w\big((1-T)u(0,b)+Tu(1,b),T,b\big).
\]
It has degree at most $d$ and $p_u(0)+p_u(1)=\T_w(u)$. A false live predicate before the coin forces $p_u\ne p$ for each old candidate if the verifier's checks pass. A live child then requires $p_u(\alpha)=p(\alpha)$. In addition to the MCA error, the fold costs at most $d|\mathcal L_D(g)|/q$.

\paragraph{Shift and openings.}
After the first fold the old word is on $D^2$ at dimension $1024$. The prover supplies a new word $g^*$ on $D$ at the same dimension \emph{before} seeing the out-of-domain challenge $\xi$. The draw includes domain points. At this intermediate node the state allows either the old live predicate or a collision at $\xi$ of two distinct polynomials from $\mathcal L_D(g^*)$, always subject to prior checks. The latter list has at most one member, so this coin costs zero.

After the answer $y$ at $\xi$, the verifier jointly samples a vector of $\ell_1$ old-domain queries and a scalar $\gamma$. Let $a_0=\xi$, $v_0=y$, and let $(a_i,v_i)$ for $1\le i\le \ell_1$ be the sampled points and the old oracle values. For a candidate table $s$ the new constraint is
\begin{equation}\label{eq:open}
 \T_w(s)+\sum_{i=0}^{\ell_1}\gamma^{i+1}P_s(a_i)
   =\tau+\sum_{i=0}^{\ell_1}\gamma^{i+1}v_i .
\end{equation}
It is implemented by adding $Y\sum_i\gamma^{i+1}\operatorname{eq}(\pi_m(a_i),\mathbf X)$ to $w$, where $\operatorname{eq}(c,b)=\prod_j(c_jb_j+(1-c_j)(1-b_j))$. Summing the new term on the Boolean cube gives the left-hand increment in~\eqref{eq:open}. Each added factor is affine in an active coordinate and is multiplied by $Y$, raising the weight bound to at most two.

If all coefficients in~\eqref{eq:open} match, the old constraint and the out-of-domain answer select at most one candidate before the positions are drawn. From a false state, its agreement with the old word is less than $1-\delta$, so all queries match with probability at most $(1-\delta)^{\ell_1}$. Otherwise, conditional on the positions, a nonzero polynomial of degree at most $\ell_1+1$ must vanish at $\gamma$. This costs at most $(\ell_1+1)/q$ since the new list is a singleton or empty.

\paragraph{Second fold and final queries.}
The second fold acts on $D$ at dimension $1024$, uses $d=2$ and leaves a word on $D^2$ at dimension $512$. The prover now sends the final table. The verifier checks its target and all earlier algebraic checks and compares its polynomial with the folded word at $\ell_2$ sampled positions. From a false state, a table satisfying the target has agreement below $1-\delta$. Thus the final cost is at most $(1-\delta)^{\ell_2}$.

\begin{table}[!ht]
\centering\small
\caption{The six verifier replies. Parameters in the middle column describe the code on which MCA is invoked. Both query vectors have length $200$.}\label{tab:coins}
\begin{tabular}{@{}llr@{}}
\toprule
Verifier reply & $(N,k,A,r)$ for MCA & Conditional error bound\\
\midrule
Batching seed $z$ & $(65536,2048,33792,3)$ & $190470/q$\\
First fold $\alpha$ & $(32768,1024,16896,1)$ & $(31746+1)/q$\\
Opening point $\xi$ & & $0$\\
Old positions and $\gamma$ & & $(33/64)^{200}+201/q$\\
Second fold challenge & $(32768,512,16896,1)$ & $(15873+2)/q$\\
Final positions & & $(33/64)^{200}$\\
\bottomrule
\end{tabular}
\end{table}

\subsection{Concrete soundness}

\begin{theorem}[Six-round soundness]\label{thm:game}
On every smooth domain of size $65\,536$ in $\F$, for every four fixed input words with $\neg\Joint(f)$ at the above threshold, weight of bound one and function $\sigma:\F\to\F$, every adaptive prover in the game with $\ell_1=\ell_2=200$ satisfies
\begin{equation}\label{eq:six}
 \Prb[\text{accept}]\le 2(33/64)^{200}+\frac{238293}{q}.
\end{equation}
Each field in Table~\ref{tab:bits} admits such a domain and gives error at most $2^{-128}$.
\end{theorem}

\begin{proof}
For both fold inputs and the new shift word, list sizes are bounded on the length-$65\,536$ domain. In fact $2\cdot31744<65536-(2^m-1)$ for $m\le11$, so two different candidates would violate the minimum distance. The two required folded dimensions, $1024$ and $512$, are at most $16896$. Restricting a weight preserves its substitution bound. The shift raises the degree limit to two, as required for the second fold. Thus all these conditions hold for every choice of earlier messages.

For each of the three MCA rows, take $L=64$ and $t=\lfloor B/2\rfloor+1$ in Theorem~\ref{thm:cap}. The first two have $2A=N+k$ and the third has $2A>N+k$. Substitution in~\eqref{eq:sum} gives the numerator $190470+31746+1+201+15873+2=238293$.

The six fields have $\nu_2(q-1)\ge16$ and $q\ge2^{147}$. Since $(33/64)^4\le2^{-3}$ and $238293<2^{18}$, each of the two terms in~\eqref{eq:six} is at most $2^{-129}$. Finally, the promise has instances on every such domain. Take all four words equal to the evaluation of $X^{2048}$. Its difference from any polynomial of degree below $2048$ has at most $2048$ roots.
\end{proof}

\begin{table}[ht]
\centering\small
\caption{Floors of $-\log_2$ of the right side of~\eqref{eq:six}, computed by exact integer comparisons. Superscripts denote extension degrees.}\label{tab:bits}
\begin{tabular}{@{}lrrrrrr@{}}
\toprule
& KoalaBear$^5$ & BabyBear$^5$ & KoalaBear$^8$ & BabyBear$^8$ & Goldilocks$^3$ & Mersenne31$^8$\\
\midrule
Bits &137&136&190&190&174&190\\
\bottomrule
\end{tabular}
\end{table}

\begin{analytic}[Query allocation]
Changing the two sample sizes gives the same calculation with
\[
 (33/64)^{\ell_1}+(33/64)^{\ell_2}+(238093+\ell_1)/q .
\]
At $\ell_1=\ell_2=135$ the smallest field in Table~\ref{tab:bits} already suffices. With $q_0=2013265921^5$ the integer test is
$2^{128}(2q_0\,33^{135}+238228\cdot64^{135})\le q_0\,64^{135}$.
For $\ell_1+\ell_2\le269$, the first two terms alone exceed $2^{-128}$ by the arithmetic--geometric mean inequality, since $2^{258}33^{269}>64^{269}$. The minimum of $270$ queries concerns this expression alone. One may further replace each query base by $16895/32768$ because a failed large-set test leaves at most $16895$ agreements on $D^2$. The six floors at $200$ are unchanged.
\end{analytic}

This is an interactive oracle calculation. A commitment layer must separately justify the fixed-oracle assumption. Hash binding, the Fiat--Shamir transform, grinding, biased field sampling and correspondence between a serialized transcript and this game require their own analysis.

\section{Formalization, kernel evidence and reference calculations}\label{sec:formal}

\paragraph{Interfaces.}
The standalone count takes an injective evaluation map and a bijective enumeration of the challenge field. The bridge imports the WHIR definitions of the evaluation subspace, restricted fits and bad seeds. In particular, \id{bad\_eq\_badSeeds} is an equality of finite sets. The cardinality statement then supplies MCA by division by the field size. One can use the injective-domain interface at a fold without exhibiting a generator for the original enumeration.

The proof of Theorem~\ref{thm:cap} uses \id{direct\_upper} and \id{flexible\_upper}. In the latter the strict moment inequality uses natural subtraction. A zero truncated residual cannot pass it. In Lemma~\ref{lem:curve}, the exported Lean lemma \id{debit\_at} requires $L\ge r+2$, whereas $L=r+1$ follows directly from~\eqref{eq:curve}. The list checker \id{segments} threads the next threshold through the endpoint tests, and \id{interval\_mca} transfers a successful list to the imported predicate. Theorem~\ref{thm:subset} is \id{subset\_average}. For Theorem~\ref{thm:attain}, \id{exact\_max} takes the fixed-cutoff conditions and both subgroup hypotheses. The predicates for the 34 cases in \id{profile\_exact} reduce to explicit arithmetic on primes, degrees and rows.

At the protocol boundary \id{live\_bad} proves~\eqref{eq:live}. The generic \id{powers\_soundness} takes both an integer check and the suffix conditions. The concrete proof uses \id{batch\_probability} with \id{initial\_four} and \id{suffix\_conditions}, discharging those conditions for all continuations. The resulting \id{four\_probability} quantifies over the domain and the adaptive strategy. The six field corollaries establish existence of a suitable domain followed by the universal input, weight, target and strategy guarantee. The floors in Table~\ref{tab:bits} are separate calculations.

\paragraph{Evidence and provenance.}
The Lean~4.35.0 development and reference calculators are distributed in the companion artifact~\cite{companion}. Its archived evidence records module replay with \texttt{leanchecker}, export with \texttt{lean4export}~3.1.0, and checks of the exported declarations by \texttt{leanchecker-paranoid} and \texttt{nanoda\_bin}. The exporter transports the terms. The reported axiom set is $\{\id{propext},\id{Classical.choice},\id{Quot.sound}\}$. The offline archive check verifies hashes, root coverage, declaration kinds and axiom reports. Replaying these checks does not type-check the terms anew. For the two KoalaBear$^5$ four-word starting profiles, the calculators retain \texttt{upper\_only} to reflect the archived Lean scope, while Section~\ref{sec:sharp} establishes attainment analytically.

The schedule and its local soundness lemmas come from the WHIR development~\cite{prior}. Its larger Johnson-bound proof adapts work of Fabio Lama~\cite{lama}. The present dependency set uses the schedule and two-word interface without that adapted subtree. Other formal results address closely related layers. ArkLib~\cite{ark} proves MCA bounds for polynomial generators and round-by-round soundness of batched FRI. CSLib Frontier~\cite{csl} includes weighted curve bounds and interactive WHIR theorems with unique-decoding and beyond-unique hypotheses. The Least Authority project~\cite{la} develops a WHIR blueprint. The comparison here concerns the explicit finite counts and their use in the four-input game.

\paragraph{Executable arithmetic.}
The Rust and Python calculators are independently written reference implementations. The tests compare outputs and recompute inequalities with rational arithmetic. For the fallback the two equal ratios
\[
 \frac{\binom Nk}{\binom Ak}=\frac{\binom NE}{\binom{N-k}E}
\]
allow the shorter product. In the $k$-factor ratio each factor is at least $1+E/N$. If the direct test failed, $E>0$, so every $\lceil N/E\rceil$ factors at least double the product. This allows early termination at the cardinality bound. For $k\le N/2$ and $r\le62$, failure implies $E>N/128$, and the field sizes in Table~\ref{tab:fields} use at most 248 bits.

The adapter projects a \texttt{soundcalc} configuration~\cite{sc} to a single powers event with zero batching grinding. The batch size counts received words. The caller supplies the threshold, domain, sampling contract and witness convention. The separate \texttt{soundcalc-lean} project~\cite{scl} formalizes calculator formulas and exact bit comparisons. Here no extraction or refinement theorem connects the executable calculators to the Lean proofs.

\section{Concluding remarks}

For the prescribed subgroups, the number of coefficient curves accounts for the abrupt change in the extremal examples. The split cubic settles the two remaining starting counts but uses three spatial degrees after the common vanishing factor. Only one is available at $2A=N+k$. Determining the exact four-word count there over the degree-five KoalaBear extension is a concrete next case. More generally, it would be useful to understand when a sharp finite multiplier persists as agreement approaches the Johnson threshold, where the two-curve packing argument need no longer apply.

\section*{Author Contributions and Use of AI}
Qian Peng and Peiwei Wu conceived the research program, formulated the theoretical framework and proof strategy, reviewed and revised the manuscript and the Lean 4 formalization scope, and take responsibility for the content of the paper. AI assistants (Antigravity and Codex) contributed to proof exploration, Lean 4 formalization, verification scripting, and manuscript drafting.

\end{document}